\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\,dt}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\osc}{osc}

\title[Dispersion-free rotation shifts]{The sharp total-variation cost of a dispersion-free\\ rotation shift for Hill's equation}
\author{Zhisong He}
\address{Independent researcher. ORCID: 0009-0000-2225-2186}
\date{31 December 2026}

\begin{document}
\begin{abstract}
Let $V$ be a $\pi$-periodic potential and let $\nu(\rho)$ be the rotation number of $y''+(\rho^2+V)y=0$. We ask how much $V$ must vary in order to raise the rotation number at a high frequency $p$ by a given amount $\delta>0$, while $\nu'(p)=1$ and $\nu''(p)=0$ keep their free values. The total variation of $V$ over a period must be of order $p^{3/2}$. We find the sharp constant for every fractional part of $p$, both for nonnegative potentials and for potentials of arbitrary sign. Let $p=N+\alpha$ with $\alpha+\delta\notin\Z$, $N\to\infty$, and put $c=|\cos\pi(\alpha+\delta)|$. For $V\ge0$ the constant is $4\sqrt{2\delta}\,(1+c)$, and the variation of an extremal sequence concentrates at two points half a period apart with masses in the ratio $1:c$. Without a sign condition it is $8\sqrt{\delta/J(c)}$, where $J$ is given by an explicit minimax over two real variables, $J(0)=\frac94$ and $J(c)\to\frac32$ as $c\to1$. Here extremal potentials have two levels, and their two jumps are equally large and separated by a distance that depends on $c$. In this second problem a slow modulation of $V$ and reflection at its jumps compete. The proof rests on the observation that the variance of the modulation and the reflection terms are given by the same kernel. This turns the question into the maximization of a convex quadratic functional of measures, whose positivity we read off from an explicit Fourier series and whose maximizers have two atoms.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The problem}
For a real $C^1$ potential $V$ with $V(t+\pi)=V(t)$ consider Hill's equation
\begin{equation}\label{hill}
y''+(\rho^2+V(t))\,y=0,\qquad T(V)=\int_0^\pi|V'(t)|\dd .
\end{equation}
Let $\nu(\rho)=\nu(\rho;V)$ be its rotation number per unit time, normalized by $\nu(\rho;0)=\rho$, and let $C(\rho)$ be half the trace of the transfer matrix over one period. We call $\rho$ \emph{strictly elliptic} if $|C(\rho)|<1$; there $\nu$ is smooth and
\begin{equation}\label{Cnu}
C(\rho)=\cos(\pi\nu(\rho)).
\end{equation}
Derivatives in $\rho$, written as primes on $\nu$, $C$ and other spectral quantities, are always taken with the whole potential fixed. Fix $\delta>0$. We say that $(p,V)$, $p>0$, is a \emph{matching pair} if $p$ is strictly elliptic and
\begin{equation}\label{match}
\nu(p)=p+\delta,\qquad \nu'(p)=1,\qquad \nu''(p)=0 .
\end{equation}

If $t$ is a space variable, $x_0$ is time and $u_{x_0x_0}=u_{tt}+V(t)u$, then $\pi\nu(\rho)$ is the Bloch phase per period at frequency $\rho$, $\pi\nu'$ is the corresponding group delay per period, and $\nu''$ is the second-order dispersion. Condition \eqref{match} says that, at the single frequency $p$, the medium shifts the Bloch phase by $\pi\delta$ while the group delay and the second-order dispersion keep their free values. This is the sense of ``dispersion-free'' in the title. A constant potential cannot do this: if $V$ is constant and $\nu(p)=p+\delta$, then $\nu'(p)=p/(p+\delta)<1$. The missing amount, about $\delta/p$, has to come from variation of $V$ that interacts with the solution, and the question is how much variation is needed.

If $p+\delta$ is an integer then \eqref{match} would give $C(p)=\pm1$, so there are no matching pairs. For $\alpha+\delta\notin\Z$ let $\mathcal C_\delta(\alpha)$ be the infimum of
\[
\liminf_{N\to\infty}\frac{T(V_N)}{p_N^{3/2}}
\]
over all sequences of matching pairs $(p_N,V_N)$ with $p_N=N+\alpha$, defined for large $N$, whose potentials are $C^1$. Let $\mathcal C_\delta^+(\alpha)$ be the same infimum under the additional condition $V_N\ge0$.

\subsection{Nonnegative potentials}
\begin{theorem}\label{main}
For every $\delta>0$ and every $\alpha$ with $\alpha+\delta\notin\Z$,
\[
\mathcal C^+_\delta(\alpha)=4\sqrt{2\delta}\,\bigl(1+|\cos\pi(\alpha+\delta)|\bigr).
\]
The value is the same if $V$ is required to be of the form $Z^2$ with $Z$ real-analytic, even and $\pi$-antiperiodic. In that class there are, for all large $N$, matching pairs with $p_N=N+\alpha$ exactly and
\[
T(V_N)/p_N^{3/2}=4\sqrt{2\delta}\,\bigl(1+|\cos\pi(\alpha+\delta)|\bigr)+O_{\alpha,\delta}(N^{-1/2}).
\]
\end{theorem}

If the fractional part of $p$ is free, the smallest possible constant is $4\sqrt{2\delta}$, and it requires $\cos\pi(p+\delta)\to0$. For the half-unit shift $\delta=\frac12$ the formula becomes $4(1+|\sin\pi\alpha|)$. For instance, it gives $4$ at $p=N$ and $4+2\sqrt2$ at $p=N-\frac14$.

\begin{theorem}\label{rigid}
Fix $\delta>0$. Let $(p,V)$ run through matching pairs with $V\ge0$, $p\to\infty$, $|\cos\pi(p+\delta)|\to c_0\in[0,1)$ and $T(V)/p^{3/2}\to4\sqrt{2\delta}(1+c_0)$. Then
\[
p\,\nu'''(p)\to2\pi^2\delta .
\]
Moreover, regarded as probability measures on the circle of length $\pi$ and suitably translated, the measures $|V'|\dd/T(V)$ converge weakly to
\[
\frac1{1+c_0}\,\delta_0+\frac{c_0}{1+c_0}\,\delta_{\pi/2},
\]
where $\delta_x$ is the unit mass at $x$.
\end{theorem}

For $c_0=0$ all the variation gathers at one point. In that case we also have a rate.

\begin{proposition}\label{quant}
Fix $\delta>0$. For a matching pair with $V\ge0$ put $\eta=|T(V)p^{-3/2}-4\sqrt{2\delta}|+p^{-1/2}$. If $\eta$ is small enough, then
\[
|\cos\pi(p+\delta)|=O(\eta),\qquad |p\,\nu'''(p)-2\pi^2\delta|=O(\eta),\qquad
\frac1{T(V)}\int_0^\pi d(t,t_p)\,|V'(t)|\dd=O(\eta)
\]
for some $t_p$, where $d$ is the distance on the circle of length $\pi$. The constants depend only on $\delta$.
\end{proposition}

\subsection{Potentials of arbitrary sign}
If $V\ge0$, the slow part of $V$ is bounded by its mean, which is about $2\delta p$. Without the sign condition $V$ can be of size $p^{3/2}$ in both directions on sets of positive measure. Such a modulation reduces the missing group delay $\delta/p$ at second order. It also costs variation, and its jumps reflect. For $0\le c<1$ put
\begin{equation}\label{J}
J(c)=\min_{0\le\kappa\le(1+c)/2}\ \frac{1+\max\limits_{0\le x\le1}\Bigl\{\bigl[(c-\kappa(1-x))^2+(1-c^2)x\bigr]^{1/2}+L_\kappa(1-x)\Bigr\}}{L_\kappa},\ \ L_\kappa=1-c^2+2\kappa c .
\end{equation}

\begin{theorem}\label{signed}
For every $\delta>0$ and every $\alpha$ with $\alpha+\delta\notin\Z$,
\[
\mathcal C_\delta(\alpha)=8\sqrt{\frac{\delta}{J(c)}},\qquad c=|\cos\pi(\alpha+\delta)| .
\]
There are real-analytic even potentials $V_N$ which form matching pairs with $p_N=N+\alpha$ for all large $N$ and satisfy $T(V_N)/p_N^{3/2}=8\sqrt{\delta/J(c)}+O_{\alpha,\delta}(N^{-1/2})$. The function $J$ is continuous on $[0,1)$, $J(0)=\frac94$, and
\begin{equation}\label{Jb}
1+\frac1{1+c^2}\le J(c)\le\frac{5+c}{2(1+c)} .
\end{equation}
\end{theorem}

For example, if the fractional part of $p$ is such that $c=0$, the constants with and without sign condition are $4\sqrt{2\delta}\approx5.66\sqrt\delta$ and $\frac{16}3\sqrt\delta\approx5.33\sqrt\delta$. As $c\to1$ they tend to $8\sqrt{2\delta}\approx11.31\sqrt\delta$ and $8\sqrt{2\delta/3}\approx6.53\sqrt\delta$. The two bounds in \eqref{Jb} differ by less than $2\%$ for $c\ge\frac12$. We do not have a closed formula for $J$.

\begin{theorem}\label{signedrigid}
Fix $\delta>0$. Let $(p,V)$ run through matching pairs with $p\to\infty$, $|\cos\pi(p+\delta)|\to c\in[0,1)$ and $T(V)/p^{3/2}\to8\sqrt{\delta/J(c)}$. There are $v_*\in(0,1)$ and $\theta_*\in(0,\pi)$, depending only on $c$ and given by Lemma \ref{saddle}, such that, after suitable translations of $V$, the measures $|V'|\dd/T(V)$ on the circle converge weakly to
\[
\tfrac12\,\delta_0+\tfrac12\,\delta_{\pi(1-v_*)/2},
\]
and
\[
p\,\nu'''(p)\to\pi^2\delta\Bigl(2-\Bigl(2-\frac{v_*\sin\theta_*}{\sqrt{1-c^2}}\Bigr)\frac{1-v_*^2}{J(c)}\Bigr).
\]
\end{theorem}

For $c=0$ we have $v_*=\frac12$ and $\theta_*=\frac\pi2$. The two jumps are then a quarter period apart and $p\,\nu'''(p)\to\frac32\pi^2\delta$, in contrast to one place and $2\pi^2\delta$ for $V\ge0$.

\subsection{Idea of the proof}
A Liouville transformation turns \eqref{hill} into a system with coupling $\zeta=V'/(4(\rho^2+V))$, whose $L^1$ norm $H$ is at most $T(V)/(4p^2)$. The half-trace is then a series of ordered integrals of even order in $\zeta$. For $T(V)\sim p^{3/2}$ the second-order term has size $H^2\sim1/p$, which is the size of the defect $\delta/p$ that a slowly varying nonnegative potential leaves in \eqref{match}. The third-order term does not occur and the fourth is negligible.

Let first $V\ge0$. The conditions \eqref{match} become scalar equations for one second-order integral, weighted by $1$, $v$ and $1-v^2$, where $v\in[-1,1]$ is the normalized derivative of the phase. Estimating them one at a time gives the order $p^{3/2}$ but not the constant. The point is that they involve the same phase, so that they can be added before absolute values are taken. We choose the multiplier so that the resulting kernel has size at most $1$, with equality possible only at $v=\pm1$ and $v=0$. Now $v=1-2(t_2-t_1)/\pi$ up to a small error, so the two cases are pairs of points that nearly coincide on the circle and pairs half a period apart. This gives the lower bound and shows where the variation of an extremal potential must lie.

For the upper bound we put pulses at these two places. A pulse of width $\pi/(2p)$, a quarter wavelength, has a rising and a falling edge whose contributions are in phase, and a shift by the same length reverses the sign. The three remaining parameters solve a limiting system with a nondegenerate root, and Brouwer's theorem gives an exact solution nearby. The step that needs care is the phase computation in Lemma \ref{limit}.

For potentials of arbitrary sign the defect $\delta/p$ is replaced by $(\delta-\sigma^2)/p$, where $\sigma^2$ is the variance of $(q-p)/\sqrt p$ and $q=(p^2+V)^{1/2}$. It seems at first that one has to optimize over a function and over the reflection terms at the same time. However, if $\Delta=t_2-t_1$ is the distance of two points, then the variance has the Green's function representation
\[
\sigma^2=-p\int_{\mathcal D}\zeta(t_1)\zeta(t_2)\,(1-v^2)
\]
up to a small error, with the same weight $1-v^2$ that occurs in the condition $\nu''(p)=0$. Therefore everything is a quadratic functional of the pair of measures $n=\sqrt p\,\zeta\dd$ and $m=e^{2i\varphi}n$, where $\varphi$ is the fast phase. In the limit $m$ and $n$ become independent, subject only to $|m|,|n|\le$ the variation measure and $\int n=0$. We take a linear combination of the two conditions with a multiplier $\kappa$. The Fourier coefficients of the resulting kernel can be computed in closed form, and they are positive in the whole range of $\kappa$ that we need; the inequality behind this is $\sin X<X$. A convex functional attains its maximum at an extreme point, and since there is one linear constraint, the extreme points have at most two atoms. What remains is a minimax problem in three real variables, which has no duality gap (Lemma \ref{saddle}).

\subsection{Related work}
For Floquet theory and the rotation number see \cite{MW,JM}. Properties of the quasimomentum of a fixed Hill operator are studied by Korotyaev \cite{K1}, with an application to wave propagation in periodic media in \cite{K2}. Extremal problems for Hill's equation have been studied for other quantities, for example for spectral gaps under pointwise bounds on the potential \cite{KO} and for the rotation number itself \cite{FZ}. Closest to the third-derivative statement is Cuccagna's work on the periodic Klein--Gordon equation \cite{C}: for a fixed smooth potential, with $E(k)$ the energy as a function of quasimomentum, Lemma 3.1 there shows that the second and third derivatives of $\sqrt{E(k)+\mu}$ do not vanish together, for $\mu>0$ outside a bounded discrete set. That is a nondegeneracy result for a fixed potential, whereas here the potential changes with $p$ and the third derivative has a definite limit. General bounds for transmission, reflection and Bogoliubov coefficients in one dimension are given by Visser \cite{V}. Such bounds control moduli only, and the sharp constant here depends on phases. We have not found the results of this paper, or the two-kernel identity behind Section \ref{sec:signed}, in the literature. Our search covered open sources and not the full MathSciNet and zbMATH databases.

\subsection{Conventions}
We fix $\delta$ and $M$ and consider only potentials with $T(V)\le Mp^{3/2}$ and $|V|\le Mp^{3/2}$, so that $p^2+V>0$ for large $p$. For matching pairs the second bound follows from the first, after enlarging $M$: by monotonicity of the rotation number in $V$, \eqref{match} implies $\min V\le2\delta p+\delta^2$ and $\max V\ge0$, and $\osc V\le\frac12T(V)$. Constants in $O(\cdot)$ depend only on $\delta$ and $M$ unless indicated, and $p$ is large. All statements are for fixed $\delta$, and no uniformity in $\delta$ is claimed. For the lower bound the restriction to $T(V)\le Mp^{3/2}$ is harmless, since we may pass to a subsequence along which $T(V)/p^{3/2}$ converges.

\section{The half-trace to second order}\label{sec:exp}

In this section we expand $C$ and its first three derivatives. The argument is standard. What has to be checked is that the errors depend only on $\delta$ and $M$, although no bound on higher derivatives of $V$ is available.

Put
\[
q=(\rho^2+V)^{1/2},\quad \zeta=\frac{q_t}{2q}=\frac{V_t}{4q^2},\quad \varphi(t)=\int_0^tq\dd,\quad P=\varphi(\pi),\quad H=\int_0^\pi|\zeta|\dd .
\]
Unless $\rho$ is displayed, everything is evaluated at $\rho=p$. Set $b=P'/\pi=\frac1\pi\int_0^\pi p/q\dd$. Since $|V|\le Mp^{3/2}$, we have $q=p(1+O(p^{-1/2}))$ uniformly in $t$, and
\begin{equation}\label{H}
H=\frac{T(V)}{4p^2}\bigl(1+O(p^{-1/2})\bigr)=O(p^{-1/2}).
\end{equation}
If $V\ge0$ then $0<b\le1$ and $H\le T(V)/(4p^2)$.
In the variables $(\sqrt q\,y,\,y_t/\sqrt q)=r(\sin\theta,\cos\theta)$ equation \eqref{hill} gives $\theta_t=q+\zeta\sin2\theta$. This change of variables is periodic and can be deformed to the identity through positive diagonal maps, so it does not change the rotation number, and therefore
\begin{equation}\label{Pnu}
|P-\pi\nu|\le H .
\end{equation}

\begin{lemma}\label{basic}
Suppose that $P=\pi(p+\delta)+O(p^{-1/2})$ and put $\sigma^2=\frac1{\pi p}\int_0^\pi(q-p)^2\dd$. Then $\sigma^2=O(1)$ and
\[
p(1-b^2)=2(\delta-\sigma^2)+O(p^{-1/2}),\qquad P''=O(p^{-2}),\qquad P'''=O(p^{-3}).
\]
If $V\ge0$, then $\sigma^2=O(p^{-1/2})$, so that $p(1-b^2)=2\delta+O(p^{-1/2})$.
\end{lemma}
\begin{proof}
The mean of $q-p$ is $\delta+O(p^{-1/2})$, and $q-p=O(p^{1/2})$. Hence $\sigma^2=O(1)$ and
\[
1-b=\frac1\pi\int_0^\pi\frac{q-p}q\dd=\frac1{\pi p}\int_0^\pi(q-p)\dd-\frac1{\pi p^2}\int_0^\pi(q-p)^2\dd+O(p^{-3/2})=\frac{\delta-\sigma^2}p+O(p^{-3/2}).
\]
The first claim follows. We have $P''=\int_0^\pi V/q^3\dd$ and $P'''=-3p\int_0^\pi V/q^5\dd$. Since $V=2p(q-p)+(q-p)^2$, the integral of $V$ is $O(p)$, and replacing $q$ by $p$ in the denominators costs relative errors $O(p^{-1/2})$ on a function of size $O(p^{3/2})$. This gives the bounds for $P''$ and $P'''$. If $V\ge0$ then $0\le q-p=O(p^{1/2})$ has bounded mean, so $\sigma^2=O(p^{-1}\cdot p^{1/2})$.
\end{proof}

By \eqref{H} and \eqref{Pnu} the hypothesis of the lemma holds for every matching pair. In the constructions it holds by definition.

For $0<t_1<t_2<\pi$ let
\[
W=\zeta(t_1)\zeta(t_2),\qquad \Psi=P-2\bigl(\varphi(t_2)-\varphi(t_1)\bigr),\qquad v=\Psi'/\pi ,
\]
and write $\int_{\mathcal D}$ for the integral over $0<t_1<t_2<\pi$. Then
\begin{equation}\label{W}
2\int_{\mathcal D}|W|=H^2 .
\end{equation}
Also $\Psi=\int_0^\pi\epsilon q\dd$ with $\epsilon=\pm1$. Hence
\begin{equation}\label{v}
v=1-\frac2\pi(t_2-t_1)+O(p^{-1/2}),
\end{equation}
and $|v|\le b\le1$ if $V\ge0$. Put $c=\cos P$ and $s=\sin P$.

\begin{lemma}\label{expansion}
Under the hypothesis of Lemma \ref{basic}, at $\rho=p$,
\begin{align}
C&=c+\int_{\mathcal D} W\cos\Psi+O(p^{-2}),\label{x0}\\
-C'/\pi&=bs+\int_{\mathcal D} W\,v\sin\Psi+O(p^{-2}),\label{x1}\\
C''/\pi^2+C&=(1-b^2)\,c+\int_{\mathcal D} W(1-v^2)\cos\Psi+O(p^{-2}),\label{x2}\\
(C'''+\pi^2C')/\pi^3&=-b(1-b^2)\,s-\int_{\mathcal D} W\,v(1-v^2)\sin\Psi+O(p^{-2}).\label{x3}
\end{align}
\end{lemma}
\begin{proof}
Write
\[
y=q^{-1/2}(\beta e^{-i\varphi}+\gamma e^{i\varphi}),\qquad y_t=-iq^{1/2}(\beta e^{-i\varphi}-\gamma e^{i\varphi}).
\]
Then $\beta_t=\zeta e^{2i\varphi}\gamma$ and $\gamma_t=\zeta e^{-2i\varphi}\beta$. Since $q(0)=q(\pi)$, the half-trace is that of the $(\beta,\gamma)$ propagator followed by $\operatorname{diag}(e^{-iP},e^{iP})$. Iterating, the terms of odd order are off-diagonal, and
\begin{equation}\label{series}
C=\cos P+\sum_{k\ge2,\,k\text{ even}}\ \int_{0<t_1<\dots<t_k<\pi}\ \prod_{j=1}^k\zeta(t_j)\,\cos\Psi_k ,\qquad
\Psi_k=P-2\sum_{j=1}^{k/2}\int_{t_{2j-1}}^{t_{2j}}q\dd .
\end{equation}
Each $\Psi_k$ is again $\int\epsilon q$ with $\epsilon=\pm1$, so that $\Psi_k'=O(1)$, $\Psi_k''=O(p^{-3/2})$ and $\Psi_k'''=O(p^{-5/2})$, uniformly in $k$, because $|V|\le Mp^{3/2}$. In $\zeta=V_t/(4q^2)$ only the denominator depends on $\rho$. Hence for $j\le3$ the $j$-th derivative of the product of the $\zeta(t_i)$ is bounded by $C_jk^jp^{-j}$ times its modulus, also where the product vanishes. The moduli integrate to $H^k/k!$. The same bounds, with $p$ replaced by $p-1$, hold for $|\rho-p|\le1$ and justify differentiating the series term by term. The terms with $k\ge4$ contribute $O(H^4)=O(p^{-2})$ to $C$ and to its first three derivatives. In the term $k=2$, every contribution in which a derivative falls on $W$ is $O(H^2/p)=O(p^{-2})$, and those in which $\Psi$ is differentiated twice or more in one factor are $O(H^2p^{-3/2})$. In the free term $\cos P$, those containing $P''$ or $P'''$ are $O(p^{-2})$ by Lemma \ref{basic}. What remains is displayed in \eqref{x0}--\eqref{x3}.
\end{proof}

The errors are absolute; nothing has been divided by $\sin\pi\nu$, so the expansion does not degenerate near a band edge.

\section{Nonnegative potentials: the lower bound}\label{sec:lower}

Let $(p,V)$ be a matching pair and $X=\pi(p+\delta)$. Up to \eqref{e2} the sign of $V$ plays no role. By \eqref{Cnu} and \eqref{match},
\begin{equation}\label{data}
C=\cos X,\qquad -C'/\pi=\sin X,\qquad C''/\pi^2+C=0 .
\end{equation}
Let $u=(c,bs)$ and let $e$ be the vector of the integrals and errors in \eqref{x0}, \eqref{x1}, so that $u+e$ is a unit vector and $|e|=O(1/p)$. In particular
\begin{equation}\label{cX}
|c-\cos X|+|bs-\sin X|=O(1/p),\qquad |\cos X|=|\cos\pi(p+\delta)| .
\end{equation}
From $1=|u|^2+2u\cdot e+|e|^2$ and $|u|^2=1-(1-b^2)s^2$, and from \eqref{x2},
\begin{align}
(1-b^2)s^2&=2\int_{\mathcal D} W\bigl(c\cos\Psi+bs\,v\sin\Psi\bigr)+O(p^{-2}),\label{e1}\\
(1-b^2)c&=-\int_{\mathcal D} W(1-v^2)\cos\Psi+O(p^{-2}).\label{e2}
\end{align}

Now let $V\ge0$. We combine the two before estimating. Add $2\mu$ times \eqref{e2} to \eqref{e1}. The left side becomes $(1-b^2)(s^2+2\mu c)$. In the kernel, the coefficient of $\cos\Psi$ becomes $c-\mu(1-v^2)$. At $v=\pm1$ this does not depend on $\mu$, and at $v=0$ it equals $c-\mu$. So we can increase $\mu c$ at no cost as long as $|c-\mu|\le1$. The best choice is
\[
\mu=c+\varsigma,\qquad \varsigma=\sgn c\quad(\varsigma=1\text{ if }c=0),
\]
for which $s^2+2\mu c=(1+|c|)^2$. This gives
\begin{equation}\label{joint}
(1-b^2)(1+|c|)^2=2\int_{\mathcal D} W\Bigl(\bigl[(c+\varsigma)v^2-\varsigma\bigr]\cos\Psi+bs\,v\sin\Psi\Bigr)+O(p^{-2}).
\end{equation}
By the Cauchy--Schwarz inequality the kernel is at most $f(v^2)^{1/2}$, where
\[
f(x)=\bigl((c+\varsigma)x-\varsigma\bigr)^2+b^2s^2x .
\]
Here $f(0)=1$ and $f(1)=c^2+b^2s^2\le1$. The leading coefficient of $f$ is $(1+|c|)^2\ge1$, so on $[0,1]$ the function $f$ lies below its chord by $(1+|c|)^2x(1-x)$. Hence
\begin{equation}\label{f}
f(x)\le1-x(1-x),\qquad 0\le x\le1 .
\end{equation}
Multiplying \eqref{joint} by $p$ and using Lemma \ref{basic}, \eqref{W} and \eqref{H}, we obtain
\begin{equation}\label{chain}
2\delta(1+|c|)^2-O(p^{-1/2})\le2p\int_{\mathcal D}|W|\,f(v^2)^{1/2}\le pH^2\le\frac{T(V)^2}{16p^3}.
\end{equation}
With \eqref{cX} this is a lower bound for all matching pairs with $V\ge0$ and $T(V)\le Mp^{3/2}$:
\begin{equation}\label{lower}
\frac{T(V)}{p^{3/2}}\ge4\sqrt{2\delta}\,\bigl(1+|\cos\pi(p+\delta)|\bigr)-O(p^{-1/2}).
\end{equation}
In particular $\mathcal C^+_\delta(\alpha)\ge4\sqrt{2\delta}(1+|\cos\pi(\alpha+\delta)|)$.

\section{Nonnegative potentials: the construction}\label{sec:upper}

\subsection{What the potential has to look like}
Equality in \eqref{chain} requires aligned phases and, in particular, $v\in\{0,\pm1\}$ on the support of $W$, that is, two places half a period apart. Let the variation there, measured by $\sqrt p\int|\zeta|$, be $h$ and $g$, with all edges at one place in phase. Pairs at the same place then contribute $\frac12(h^2+g^2)$ and pairs at different places $hg$. Equations \eqref{e1} and \eqref{e2} ask for $\frac12(h^2+g^2)=\delta(1+c^2)$ and $hg=2\delta|c|$. Hence $\{h,g\}=\{\sqrt{2\delta},\sqrt{2\delta}\,|c|\}$, and the total is $\sqrt{2\delta}(1+|c|)$, as it should be.

A positive pulse of width $w=\pi/(2p)$ has edges at which $2\varphi$ differs by about $\pi$, while $\zeta$ has opposite signs. The edges are therefore in phase. Moving the pulse by $\pi/(2p)$ reverses the sign of its contribution, and this provides both signs that \eqref{e2} may need. Finally, an even antiperiodic function vanishes at $\frac\pi2$. If a large pulse sat there, its square would have to drop to zero in the middle and the variation would double. We therefore place a symmetric pair of pulses beside $\frac\pi2$.

\subsection{Construction}
Fix $\alpha$ with $\alpha+\delta\notin\Z$, let $p=N+\alpha$, $w=\pi/(2p)$ and $\varepsilon=p^{-4}$. For $0<a<\frac\pi2$ let
\[
\Phi_a(t)=\frac12\Bigl[1+\tanh\frac{\cos2t-\cos2a}{2\varepsilon\sin2a}\Bigr].
\]
This is a real-analytic, even, $\pi$-periodic approximation of the indicator of $\{|t|<a\}$ with transition layers of width $O(\varepsilon)$ at $\pm a$. With $x_-=\pi/(2p)$ and $x_+=2\pi/p$ define
\[
F_0(t)=\Phi_{w/2}(t),\qquad
F_\pm(t)=\Phi_{x_\pm+w/2}\bigl(t+\tfrac\pi2\bigr)-\Phi_{x_\pm-w/2}\bigl(t+\tfrac\pi2\bigr).
\]
Thus $F_0$ is one pulse of width $w$ at $0$, and $F_+$, $F_-$ are pairs of pulses of width $w$ centred at $\frac\pi2\pm x_+$ and $\frac\pi2\pm x_-$. Since $a\mapsto(\cos2t-\cos2a)/\sin2a$ has derivative $2(1-\cos2t\cos2a)/\sin^22a>0$, we have $F_\pm\ge0$. For real $d$ and $h,g_+,g_-\ge0$ put
\begin{equation}\label{V}
V=\bigl(B+2p^{3/2}hF_0+p^{3/2}g_+F_++p^{3/2}g_-F_-\bigr)\tanh^2\frac{\cos t}{\varepsilon},
\end{equation}
where the constant $B$ is determined by
\begin{equation}\label{B}
P=X+d/p,\qquad X=\pi(p+\delta).
\end{equation}
For parameters in a bounded set, the pulses change $P$ by $O(p^{-1/2})$, and $P$ is continuous and strictly increasing in $B$. Hence $B$ exists, is unique, depends continuously on the parameters and satisfies $B=2\delta p+O(p^{1/2})>0$. So $V=Z^2$ with $Z=(B+\cdots)^{1/2}\tanh(\cos t/\varepsilon)$ real-analytic, even and $\pi$-antiperiodic. The second factor in \eqref{V} is within $O(e^{-1/(p\varepsilon)})$ of $1$ on the pulses and costs $O(p)$ in variation, so
\begin{equation}\label{T}
T(V)\le4p^{3/2}(h+g_++g_-)+O(p).
\end{equation}

\begin{lemma}\label{limit}
Let $\gamma=g_+-g_-$, $S=\frac12(h^2+\gamma^2)$, $R=h\gamma$, $c_*=\cos X$ and $s_*=\sin X$. Then, uniformly for parameters in a bounded set,
\[
\mathcal F_p:=p\begin{pmatrix}C-\cos X\\-C'/\pi-\sin X\\C''/\pi^2+C\end{pmatrix}
=\begin{pmatrix}c_*S+R-s_*d\\ s_*S+c_*d-\delta s_*\\ R+2\delta c_*\end{pmatrix}+O(p^{-1/2}).
\]
\end{lemma}
\begin{proof}
By \eqref{T} and \eqref{B} we may use Lemmas \ref{basic} and \ref{expansion}. We have $c=c_*-s_*d/p+O(p^{-2})$, $bs=s_*+(c_*d-\delta s_*)/p+O(p^{-3/2})$ and $p(1-b^2)=2\delta+O(p^{-1/2})$. These account for the terms without $S$ and $R$, and it remains to compute the integrals over $\mathcal D$.

We use $[-\frac\pi4,\frac{3\pi}4]$ as the period. This amounts to translating $V$, which does not change $C(\rho)$ for any $\rho$, and in \eqref{x0}--\eqref{x2} only $P$ and differences of $\varphi$ occur. Set $m=\sqrt p\,\zeta e^{2i\varphi}\dd$, a complex measure of bounded mass, so that
\begin{equation}\label{m}
p\int_{\mathcal D} We^{i\Psi}g(v)=e^{iP}\int_{t_1<t_2}g(v)\,dm(t_1)\,\overline{dm(t_2)}
\end{equation}
for each weight $g=1,v,1-v^2$. The zero at $\frac\pi2$ carries mass $\sqrt p\cdot O(B/p^2)=O(p^{-1/2})$ and may be ignored. All other mass sits in the layers at the edges of the pulses. Since $q=p(1+O(p^{-1/2}))$, the integral of $\sqrt p\,\zeta$ over a layer is, up to $O(p^{-1/2})$, equal to $\pm\frac h2$ for $F_0$ and $\pm\frac{g_\pm}4$ for $F_\pm$, with the sign $+$ at rising and $-$ at falling edges.

Now we compute the phases. Let $\varphi_0=\varphi(0)$. As $V$ is even about $0$ and about $\frac\pi2$, we have $\varphi(\frac\pi2)=\varphi_0+\frac12P$ exactly. All edges lie within $O(1/p)$ of $0$ or $\frac\pi2$, so replacing $q$ by $p$ between an edge and the nearest of these points changes $\varphi$ by $O(p^{-1/2})$. At the edges $\mp\frac w2$ of $F_0$ we have $2\varphi=2\varphi_0\mp\frac\pi2$, and the masses are
\[
\tfrac h2e^{2i\varphi_0-i\pi/2}\qquad\text{and}\qquad-\tfrac h2e^{2i\varphi_0+i\pi/2}.
\]
Both equal $-\frac i2he^{2i\varphi_0}$. The pulses of $F_\pm$ are treated in the same way with $\varphi_0$ replaced by $\varphi_0+\frac12P$ and an extra factor $e^{\pm2ipx}$ from the displacement $\pm x$ of the centre. This factor is $1$ for $x=x_+$ and $-1$ for $x=x_-$. Each of the four edges of $F_+$ therefore has mass $-\frac i4g_+e^{2i\varphi_0+iP}$, and each of the four edges of $F_-$ has mass $+\frac i4g_-e^{2i\varphi_0+iP}$.

Consider pairs in the same group, near $0$ or near $\frac\pi2$. There $v=1+O(p^{-1/2})$. The masses in a group are real multiples of one complex number, so the ordered double integral is half the square of the modulus of their sum, pairs within one layer included. The two groups give $\frac12h^2$ and $\frac12\gamma^2$, and together they contribute $e^{iP}S$ to \eqref{m} with $g=1$ or $v$, and $O(p^{-1/2})$ with $g=1-v^2$. For $t_1$ near $0$ and $t_2$ near $\frac\pi2$ we have $v=O(p^{-1/2})$, and the contribution is
\[
e^{iP}\cdot\bigl(-ihe^{2i\varphi_0}\bigr)\,\overline{\bigl(-i\gamma e^{2i\varphi_0+iP}\bigr)}=h\gamma=R
\]
with $g=1$ or $1-v^2$, and $O(p^{-1/2})$ with $g=v$. Taking real parts for $g=1$ and $g=1-v^2$ and the imaginary part for $g=v$, and replacing $e^{iP}$ by $e^{iX}$, we obtain the claim.
\end{proof}

\subsection{Exact matching}
Let $\mathcal F(d,h,\gamma)$ denote the limiting vector in Lemma \ref{limit}. At a zero the third row gives $R=-2\delta c_*$. Multiplying the first two rows by $c_*$ and $s_*$ and adding, we get $S=\delta(1+c_*^2)$, and then $d=-\delta c_*s_*$, since $s_*\ne0$. So
\[
(d_*,h_*,\gamma_*)=\bigl(-\delta c_*s_*,\ \sqrt{2\delta},\ -\sqrt{2\delta}\,c_*\bigr)
\]
is a zero. The Jacobian determinant of $\mathcal F$ with respect to $(d,S,R)$ is $-(s_*^2+c_*^2)=-1$, and that of $(S,R)$ with respect to $(h,\gamma)$ is $h^2-\gamma^2$, which equals $2\delta s_*^2=2\delta\sin^2\pi(\alpha+\delta)>0$ at the zero. For fixed $\alpha$ the pair $(c_*,s_*)$ depends only on the parity of $N$, so the constants below can be chosen independently of $N$.

The parameters $g_\pm$ must be nonnegative. If $c_*\ne0$ then $\gamma_*\ne0$, and near the zero we take $g_+=\max(\gamma,0)$ and $g_-=\max(-\gamma,0)$. If $c_*=0$ then $\gamma_*=0$, and we take $g_-=Kp^{-1/2}$ and $g_+=g_-+\gamma$ with a constant $K$ to be chosen.

Write $y=(d,h,\gamma)$ and $\mathcal J=D\mathcal F(y_*)$. By Lemma \ref{limit}, $|\mathcal F_p-\mathcal F|\le C_1p^{-1/2}$ near $y_*$, where $C_1$ does not depend on $K$ as long as $Kp^{-1/2}\le1$. Moreover $\mathcal F_p$ is continuous, because $V$ depends continuously on $y$. Let $C_2=2\|\mathcal J^{-1}\|C_1$. For large $p$ the continuous map $y\mapsto y-\mathcal J^{-1}\mathcal F_p(y)$ sends the ball $|y-y_*|\le C_2p^{-1/2}$ into itself, so by Brouwer's theorem $\mathcal F_p$ has a zero in this ball. In the case $c_*=0$ we choose $K>C_2$, which ensures $g_+>0$.

At this zero $C=\cos X$. Since $|\pi\nu-X|\le H+|d|/p=O(p^{-1/2})$ by \eqref{Pnu} and \eqref{B}, and since $X$ stays at a fixed positive distance from $\pi\Z$, we conclude that $\pi\nu=X$ and that $p$ is strictly elliptic. Differentiating \eqref{Cnu}, the second and third rows give $\nu'(p)=1$ and then $\nu''(p)=0$. Finally $h_*+|\gamma_*|=\sqrt{2\delta}(1+|\cos\pi(\alpha+\delta)|)$, so \eqref{T} yields
\[
\frac{T(V)}{p^{3/2}}\le4\sqrt{2\delta}\,\bigl(1+|\cos\pi(\alpha+\delta)|\bigr)+O_{\alpha,\delta}(p^{-1/2}).
\]
Together with \eqref{lower} this proves Theorem \ref{main}.

\begin{remark}\label{two}
The limiting system is symmetric in $h$ and $|\gamma|$, so for $c_*\ne0$ it has a second zero, and there is a second family, in which the larger variation sits near $\frac\pi2$. We make no uniqueness claim. Our argument does not give an error bound uniform in $\alpha$ as $\alpha+\delta$ approaches an integer, because the determinant tends to zero there.
\end{remark}

\section{Nonnegative potentials: extremal sequences}\label{sec:rigid}

\begin{proof}[Proof of Theorem \ref{rigid}]
By \eqref{cX} we have $|c|\to c_0$. Both ends of \eqref{chain} tend to $2\delta(1+c_0)^2$, so $pH^2\to2\delta(1+c_0)^2$ and $p\int_{\mathcal D}|W|(1-f(v^2)^{1/2})\to0$. Since $1-f^{1/2}\ge\frac12(1-f)$, \eqref{f} gives
\begin{equation}\label{conc}
p\int_{\mathcal D}|W|\,v^2(1-v^2)\to0 .
\end{equation}

\emph{The third derivative.} In \eqref{x3} the integral is $o(1/p)$, because
\[
\Bigl(p\int_{\mathcal D}|W||v|(1-v^2)\Bigr)^2\le p\int_{\mathcal D}|W|\cdot p\int_{\mathcal D}|W|v^2(1-v^2)^2\to0
\]
by \eqref{conc}. On the other hand, differentiating \eqref{Cnu} three times and inserting \eqref{match}, the left side of \eqref{x3} equals $-\sin(\pi\nu)\,\nu'''/\pi^2$. Hence $\sin(\pi\nu)\,p\nu'''/\pi^2=p\,b(1-b^2)s+o(1)=2\delta s+o(1)$. By \eqref{cX}, $s-\sin\pi\nu=O(1/p)$, and $|s|\to(1-c_0^2)^{1/2}>0$. Therefore $p\nu'''\to2\pi^2\delta$.

\emph{Concentration.} By Lemma \ref{basic} the density of $|V'|\dd/T(V)$ with respect to $\lambda_p=|\zeta|\dd/H$ tends uniformly to $1$, so it is enough to consider $\lambda_p$. By \eqref{v},
\begin{equation}\label{vd}
|v|=1-\frac2\pi d(t_1,t_2)+O(p^{-1/2}).
\end{equation}
Let $\lambda$ be a weak limit of $\lambda_p$ along a subsequence. By \eqref{conc} and \eqref{vd}, $d(t_1,t_2)\in\{0,\frac\pi2\}$ for $\lambda\otimes\lambda$-almost every pair. Hence $\lambda$ is carried by two points at distance $\frac\pi2$, with masses $m$ and $1-m$, one of which may vanish. We determine $m$ from two inequalities. Taking absolute values in \eqref{e2}, multiplying by $p$, passing to the limit and dividing by $2\delta$,
\[
c_0\le\tfrac12(1+c_0)^2\cdot2m(1-m)=(1+c_0)^2m(1-m).
\]
For the converse, add $2c$ times \eqref{e2} to \eqref{e1}. This gives
\begin{equation}\label{old}
(1-b^2)(1+c^2)=2\int_{\mathcal D} W\,v\bigl(cv\cos\Psi+bs\sin\Psi\bigr)+O(p^{-2}),
\end{equation}
whose kernel is at most $|v|$. In the limit $1+c_0^2\le(1+c_0)^2(m^2+(1-m)^2)$, that is, $m(1-m)\le c_0/(1+c_0)^2$. So equality holds, and $\{m,1-m\}=\{\frac1{1+c_0},\frac{c_0}{1+c_0}\}$. After translating the larger mass to $0$ the limit does not depend on the subsequence.
\end{proof}

\begin{proof}[Proof of Proposition \ref{quant}]
For small $\eta$ we have $T(V)\le Mp^{3/2}$ with $M$ depending only on $\delta$, so the estimates above apply. The first estimate follows from \eqref{lower}. By \eqref{old},
\[
2\delta-O(p^{-1/2})\le2p\int_{\mathcal D}|W||v|\le pH^2\le\frac{T(V)^2}{16p^3}\le2\delta+O(\eta),
\]
so that $2p\int_{\mathcal D}|W|(1-|v|)=O(\eta)$, while $pH^2$ is bounded below. With \eqref{vd} we get $\iint d\,d\lambda_p\,d\lambda_p=O(\eta)$, and some $t_p$ satisfies $\int d(t,t_p)\,d\lambda_p(t)=O(\eta)$. Passing from $\lambda_p$ to $|V'|\dd/T(V)$ changes this by a factor $1+O(p^{-1/2})$. Finally $|v|(1-v^2)\le2(1-|v|)$, so the integral in \eqref{x3} is $O(\eta/p)$, and the argument for the third derivative above gives the remaining estimate, since $|\sin\pi\nu|=|\sin\pi(p+\delta)|$ is bounded below.
\end{proof}

\section{Potentials of arbitrary sign: reduction to a convex problem}\label{sec:signed}

\subsection{The variance}
Let $(p,V)$ be a matching pair with $T(V)\le Mp^{3/2}$ and $X=\pi(p+\delta)$. From now on $c=\cos X$ and $s=\sin X$; by \eqref{cX} the difference to $\cos P$ and $\sin P$ is $O(1/p)$. Put
\[
n=\sqrt p\,\zeta\dd,\qquad m=e^{2i\varphi}n,\qquad \tau=\sqrt p\,H,\qquad v_0(\Delta)=1-\frac{2\Delta}\pi,\qquad \beta(\Delta)=1-v_0(\Delta)^2 .
\]
We regard $n$ as a measure on the circle of length $\pi$. Since $\zeta=\frac12(\log q)_t$, it has integral zero. Its total variation is $\tau$, and by \eqref{H}
\begin{equation}\label{Ttau}
T(V)/p^{3/2}=4\tau+O(p^{-1/2}).
\end{equation}

\begin{lemma}\label{variance}
With $\sigma^2$ as in Lemma \ref{basic},
\[
\sigma^2=-\int_{t_1<t_2}\beta(t_2-t_1)\,dn(t_1)\,dn(t_2)+O(p^{-1/2}).
\]
\end{lemma}
\begin{proof}
Let $g=\frac12\sqrt p\log(q/p)$, so that $dn=dg$ and $(q-p)/\sqrt p=2g+O(p^{-1/2})$. The mean of $(q-p)/\sqrt p$ is $O(p^{-1/2})$, so $\sigma^2$ is four times the variance of $g$ up to $O(p^{-1/2})$. On the circle of length $\pi$ the variance of a function with derivative $n$ is
\[
-\frac12\iint \frac{\Delta}\pi\Bigl(1-\frac\Delta\pi\Bigr)dn(t_1)\,dn(t_2),\qquad\Delta=|t_1-t_2| .
\]
This is a direct computation for two opposite jumps, and the general case follows by comparing second derivatives or Fourier coefficients. Since $4\frac\Delta\pi(1-\frac\Delta\pi)=\beta(\Delta)$, the claim follows.
\end{proof}

We now add $2\kappa$ times \eqref{e2} to \eqref{e1}, as in Section \ref{sec:lower}, with a bounded real $\kappa$. We insert Lemma \ref{basic} and Lemma \ref{variance} on the left side and move the variance to the right. By \eqref{v} we may replace $v$ by $v_0$. With
\[
L=s^2+2\kappa c
\]
and division by two this gives
\begin{equation}\label{Qid}
\delta L=\mathcal Q_\kappa(m,n)+O(p^{-1/2}),
\end{equation}
where
\begin{equation}\label{Q}
\mathcal Q_\kappa(m,n)=\operatorname{Re}\int_{t_1<t_2}k(t_2-t_1)\,dm(t_1)\,\overline{dm(t_2)}-L\int_{t_1<t_2}\beta(t_2-t_1)\,dn(t_1)\,dn(t_2)
\end{equation}
and
\[
k(\Delta)=e^{iX}\bigl(c-\kappa\beta(\Delta)-is\,v_0(\Delta)\bigr),\qquad0\le\Delta\le\pi .
\]
Indeed $\operatorname{Re}\bigl(e^{iX}(A-iD)e^{2i\varphi(t_1)-2i\varphi(t_2)}\bigr)=A\cos\Psi+D\sin\Psi$ for real $A$, $D$, up to the replacement of $P$ by $X$ in $\Psi$.

We have $k(0)=1$ and $k(\pi)=e^{2iX}$. Therefore, if $m$ is continued to the line by $m(\cdot+\pi)=e^{2iX}m$, the first integral does not depend on the choice of the period, and it equals half the integral over all pairs of a continuous Hermitian kernel. The same holds for the second integral with the periodic continuation of $n$. We use these double integrals to define $\mathcal Q_\kappa(m,n)$ for all finite complex measures $m$ and real measures $n$, including measures with atoms. With this definition $\mathcal Q_\kappa$ is weakly continuous on bounded sets, and an atom of $m$ of mass $m_0$ contributes $\frac12|m_0|^2$.

\subsection{Positivity}
We only need multipliers in the range
\begin{equation}\label{range}
\kappa c\ge0,\qquad|\kappa|\le\tfrac12(1+|c|),\qquad\kappa=0\ \text{ if }c=0 .
\end{equation}

\begin{lemma}\label{positive}
Let $|c|<1$ and let $\kappa$ satisfy \eqref{range}. Then $\mathcal Q_\kappa(m,n)>0$ for all $(m,n)\ne(0,0)$ with $\int n=0$.
\end{lemma}
\begin{proof}
We expand the kernels in Fourier series. By the quasi-periodicity of $m$ the first form is diagonalized by $e^{2izt/\pi}$, $z\in X+\pi\Z$. It equals $\frac12\sum_z\lambda_z|\int e^{-2izt/\pi}dm|^2$ with
\[
\lambda_z=\frac1\pi\int_0^\pi k(\Delta)e^{-2iz\Delta/\pi}\,d\Delta
=\frac{e^{i(X-z)}}2\int_{-1}^1\bigl(c-\kappa(1-y^2)+isy\bigr)e^{-izy}\,dy ,
\]
where $\Delta=\frac\pi2(1+y)$. Here $\epsilon=e^{i(X-z)}=\pm1$, $\cos z=\epsilon c$ and $\sin z=\epsilon s$. The elementary integrals
\[
\int_{-1}^1\cos zy\,dy=\frac{2\sin z}z,\qquad
\int_{-1}^1(1-y^2)\cos zy\,dy=\frac2z\int_{-1}^1y\sin zy\,dy=\frac{4(\sin z-z\cos z)}{z^3}
\]
give
\begin{equation}\label{lambda}
\lambda_z=\frac{cs}z-\frac{2\kappa(s-zc)}{z^3}+\frac{s(s-zc)}{z^2}=\frac1{z^2}\Bigl(L-\frac{2\kappa s}z\Bigr).
\end{equation}
Note that $z\ne0$ because $s\ne0$. We claim that $\lambda_z>0$. If $\kappa s/z\le0$ this holds because $L\ge s^2>0$. If $\kappa s/z>0$, then $c\neq0$ and $z$ has the sign of $cs$. As $\tan z=s/c$, we get $\tan|z|=|s|/|c|$, and hence $|z|\ge X_0:=\arccos|c|$. Since $|s|=\sin X_0<X_0$,
\[
L-\frac{2\kappa s}z\ge s^2+2|\kappa||c|-2|\kappa|\frac{\sin X_0}{X_0}>s^2-2|\kappa|(1-|c|)\ge0
\]
by \eqref{range}. The second form in \eqref{Q} is treated in the same way. The Fourier coefficients of $\beta$ are $\frac1\pi\int_0^\pi\beta(\Delta)\cos(2j\Delta)\,d\Delta=-2/(\pi j)^2$ for $j\ne0$, and the mean of $n$ vanishes. As $L>0$, this form contributes a positive amount unless $n=0$. All series converge absolutely.
\end{proof}

\subsection{Two atoms suffice}
Let $N_\kappa(v)=\bigl[(c-\kappa(1-v^2))^2+s^2v^2\bigr]^{1/2}$ and
\begin{equation}\label{G}
G(\kappa)=1+\max_{0\le v\le1}\bigl\{N_\kappa(v)+L(1-v^2)\bigr\}.
\end{equation}
With $x=v^2$ this is the numerator in \eqref{J}, with $|c|$ and $|\kappa|$ in place of $c$ and $\kappa$.

\begin{lemma}\label{atoms}
Let $\kappa$ satisfy \eqref{range}. If $\int\max(|dm|,|dn|)\le\tau$ and $\int n=0$, then
\[
\mathcal Q_\kappa(m,n)\le\tfrac14\tau^2G(\kappa).
\]
If $\tau>0$, the bound is attained only by pairs with two atoms, at which $|m|$ and $|n|$ have mass $\frac\tau2$ each, the masses of $n$ having opposite signs.
\end{lemma}
\begin{proof}
The admissible pairs form a convex set $\mathcal K$ which is compact in the weak topology. On $\mathcal K$ the functional $\mathcal Q_\kappa$ is continuous and, by Lemma \ref{positive}, strictly convex. Hence its maximum is attained, and only at extreme points of $\mathcal K$. Without the condition $\int n=0$ the extreme points of $\mathcal K$ are the pairs with a single atom at which $m=\tau e^{i\omega}$ and $n=\pm\tau$, because these are the extreme points of $\{(\mu,\eta)\in\mathbb C\times\mathbb R:\max(|\mu|,|\eta|)\le\tau\}$. The condition $\int n=0$ is one linear equation, so every extreme point of $\mathcal K$ is a convex combination of at most two such pairs. The equation forces opposite signs of $n$ and equal weights $\frac12$. If the two atoms are at distance $\Delta$ and $v=v_0(\Delta)$, the value of $\mathcal Q_\kappa$ is
\begin{equation}\label{twoat}
\frac{\tau^2}4\Bigl(1+(c-\kappa(1-v^2))\cos\theta+sv\sin\theta+L(1-v^2)\Bigr),
\end{equation}
where $\theta$ is determined by the relative phase of $m$ at the two atoms and can take any value. This formula includes the case $\Delta=0$, where $n$ cancels. The maximum over $\theta$ is $\frac14\tau^2(1+N_\kappa(v)+L(1-v^2))$, and it depends only on $|v|$. It is not attained for coinciding atoms: with $x=v^2$ the derivative of $N_\kappa+L(1-x)$ at $x=1$ is $\frac12L-L<0$.
\end{proof}

From \eqref{Qid}, Lemma \ref{atoms} and \eqref{Ttau} we obtain, for every $\kappa$ in the range \eqref{range},
\[
\delta L\le\tfrac14\tau^2G(\kappa)+O(p^{-1/2}).
\]
Take $\kappa$ to be a minimizer of $G(\kappa)/L$ over this range. Since $G\ge2$ and, by \eqref{Jb}, $J\le\frac52$, we have $L\ge\frac45$ there, and we get
\begin{equation}\label{lowersigned}
\frac{T(V)}{p^{3/2}}\ge8\sqrt{\frac\delta{J(|\cos\pi(p+\delta)|)}}-O(p^{-1/2}).
\end{equation}
For $c=0$ only $\kappa=0$ occurs in \eqref{range}, while the minimum in \eqref{J} is over $0\le\kappa\le\frac12$. But then $L_\kappa=1$, and the numerator in \eqref{J} is at least its value $1+\frac54$ at $x=\frac14$, $\kappa=0$, because $[\kappa^2(1-x)^2+x]^{1/2}$ increases with $\kappa$. So $J(0)=\frac94$ and \eqref{lowersigned} holds in this case as well. This proves the lower bound in Theorem \ref{signed}.

\section{Potentials of arbitrary sign: no duality gap}\label{sec:gap}

It has to be shown that at the optimal multiplier some maximizer in \eqref{twoat} satisfies both conditions \eqref{e1} and \eqref{e2}, and not only their combination. By symmetry we may assume $c\ge0$ and $s>0$ in the next lemma.

\begin{lemma}\label{saddle}
Let $0\le c<1$ and $s=(1-c^2)^{1/2}$. If $c>0$, the minimum in \eqref{J} is attained at a single point $\kappa_*$; if $c=0$ put $\kappa_*=0$. The maximum of
\[
h(v,\theta)=1+(c-\kappa_*(1-v^2))\cos\theta+sv\sin\theta+L(1-v^2),\qquad |v|\le1,
\]
is attained at exactly two points, $\pm(v_*,\theta_*)$ modulo $2\pi$ in $\theta$, with $0<v_*<1$ and $0<\theta_*<\pi$. With $\beta_*=1-v_*^2$ and $J=J(c)$ they satisfy
\begin{equation}\label{opt}
1+c\cos\theta_*+sv_*\sin\theta_*+s^2\beta_*=s^2J,\qquad \beta_*(2c-\cos\theta_*)=2cJ .
\end{equation}
\end{lemma}
\begin{proof}
In the first steps $\kappa_*$ denotes any minimizer. If $c=0$, then $h=1+v\sin\theta+1-v^2$, which gives $v_*=\frac12$, $\theta_*=\frac\pi2$ and \eqref{opt}. Let $c>0$ and $\bar\kappa=\frac12(1+c)$.

\emph{Uniqueness of the maximizer.} Let $0\le\kappa\le\bar\kappa$ and $x=v^2$. The function $N_\kappa^2$ is a polynomial in $x$ of degree at most two with leading coefficient $\kappa^2$, and for $\kappa>0$ its discriminant is $s^2(s^2+4\kappa(c-\kappa))$. This is positive for $\kappa<\bar\kappa$ and zero for $\kappa=\bar\kappa$. Hence for $\kappa<\bar\kappa$ the function $N_\kappa$ is strictly concave in $x\in[0,1]$, and the maximum in \eqref{G} is attained at one value of $x$. For $\kappa=\bar\kappa$ the square is perfect, and
\[
N_{\bar\kappa}=\bar\kappa x+\tfrac12(1-c),\qquad L=s^2+(1+c)c=2\bar\kappa ,
\]
so the maximum is attained only at $x=0$. At the maximum $N_\kappa\ne0$: otherwise $x=0$ and $\kappa=c$, but then $N_\kappa$ has infinite slope at $x=0$. So the maximizing $\theta$ is unique as well, up to the symmetry $(v,\theta)\mapsto(-v,-\theta)$. By Danskin's theorem $G$ is continuously differentiable on $[0,\bar\kappa]$.

\emph{The minimizer is interior.} Write the quantity in \eqref{twoat} as $\frac14\tau^2(A+\kappa D)$ with
\[
A=1+c\cos\theta+sv\sin\theta+s^2(1-v^2),\qquad D=(1-v^2)(2c-\cos\theta).
\]
At the maximizer $G=A+\kappa D$ and $G'=D$, so that $(G/L)'$ has the sign of $D/(2c)-G/L$. For $\kappa=0$ the maximizer is determined by $N_0=(c^2+s^2x)^{1/2}=\frac12$ if $c\le\frac12$ and by $x=0$ if $c>\frac12$. In the first case $\cos\theta=c/N_0=2c$ and $D=0$. In the second case $\cos\theta=1$ and $D/(2c)<1<G/L$. So the derivative is negative at $\kappa=0$. For $\kappa=\bar\kappa$ we have $x=0$ and $\cos\theta=-1$, since $c<\bar\kappa$. Hence
\[
\frac D{2c}-\frac GL=1+\frac1{2c}-\frac{5+c}{2(1+c)}=\frac{(1-c)^2}{2c(1+c)}>0 .
\]
Therefore $0<\kappa_*<\bar\kappa$ and $(G/L)'(\kappa_*)=0$. This gives $D=2cJ$ at the maximizer, and then $A=G-\kappa_*D=J(L-2\kappa_*c)=s^2J$, which is \eqref{opt}.

\emph{Position of the maximizer.} If $v_*=1$ then $D=0\ne2cJ$. If $v_*=0$, then $\cos\theta_*=\pm1$, and eliminating $J$ from \eqref{opt} gives $2c(1+c\cos\theta_*)=-s^2\cos\theta_*$. So $\cos\theta_*=-1$ and $2c(1-c)=1-c^2$, which is impossible for $c<1$. Thus $0<v_*<1$, and since $\sin\theta_*=sv_*/N_{\kappa_*}(v_*)>0$ we have $0<\theta_*<\pi$.

\emph{Uniqueness of $\kappa_*$.} For fixed $(v,\theta)$ the expression $A+\kappa D$ is affine in $\kappa$, so $G$ is convex. Since $L$ is affine and positive, the minimizers of $G/L$ form an interval, on which $G=JL$ is affine. Suppose that it has more than one point. If $(v,\theta)$ is the maximizer for some $\kappa$ in its interior, then $A+\kappa D\le G$ with equality at an interior point, hence on the whole interval, and by uniqueness of the maximizer $(v_*,\theta_*)$ would be constant there. But $\cot\theta_*=(c-\kappa(1-v_*^2))/(sv_*)$ with $0<v_*<1$ is strictly decreasing in $\kappa$. So $\kappa_*$ is unique, and $v_*$ and $\theta_*$ depend only on $c$.
\end{proof}

\begin{proof}[Proof of \eqref{Jb} and of the continuity of $J$]
The value at $\kappa=\bar\kappa$ is $(5+c)/(2(1+c))$, which is the upper bound. For the lower bound take $x=0$ in \eqref{J}. This gives $J(c)\ge1+\min_\kappa(1+|\kappa-c|)/(1-c^2+2\kappa c)$. The quotient is decreasing for $\kappa<c$. For $\kappa>c$ its derivative has the sign of $1-c^2-2c(1-c)=(1-c)^2>0$. So the minimum is at $\kappa=c$ and equals $1/(1+c^2)$. Continuity is clear, since \eqref{J} is a minimum over a continuously varying compact interval of a jointly continuous function.
\end{proof}

\subsection{Construction}
Let $\alpha+\delta\notin\Z$, $p=N+\alpha$, $X=\pi(p+\delta)$, and now again $c=\cos X$, $s=\sin X$ with their signs. Let $v_*$, $\theta_*$ and $\kappa_*$ be the quantities of Lemma \ref{saddle} for $|c|$ and $|s|$. We change signs so that $\cos\theta_*$ and $\kappa_*$ are multiplied by the sign of $c$ and $\sin\theta_*$ by that of $s$; then \eqref{opt} holds for the signed quantities. For fixed $\alpha$ they depend only on the parity of $N$. Put $\Delta_*=\frac\pi2(1-v_*)$.

The potential will have two levels on the intervals $|t|<\frac\Delta2$ and $\frac\Delta2<t<\pi-\frac\Delta2$. We prescribe the optical lengths of these intervals instead of $\Delta$ itself. For real parameters $(d,a,\theta)$ near a point to be specified let
\[
P=X+\frac dp,\quad \Phi=\tfrac12(P-\theta-\pi)+\pi j,\quad R=e^{2a/\sqrt p},
\]
\[
q_{\rm out}=\frac1\pi\Bigl(P-\Phi+\frac\Phi R\Bigr),\quad q_{\rm in}=Rq_{\rm out},\quad\Delta=\frac\Phi{q_{\rm in}} .
\]
Here the integer $j$ depends only on $p$ and is chosen so that $\Phi=p\Delta_*+O(1)$. Then $\Delta q_{\rm in}=\Phi$, $(\pi-\Delta)q_{\rm out}=P-\Phi$, and $\Delta=\Delta_*+O(p^{-1/2})$. We define
\begin{equation}\label{V2}
V=(q_{\rm out}^2-p^2)+(q_{\rm in}^2-q_{\rm out}^2)\,\Phi_{\Delta/2}(t),
\end{equation}
with the smoothed indicator $\Phi_{\Delta/2}$ of Section \ref{sec:upper} and $\varepsilon=p^{-4}$. This potential is real-analytic and even, $V=O(p^{3/2})$, and
\begin{equation}\label{T2}
T(V)\le2(q_{\rm in}^2-q_{\rm out}^2)=8a\,p^{3/2}+O(p).
\end{equation}
The smoothing changes the phases $P$ and $\Phi$ by $O(\varepsilon p^{1/2})$, which is negligible.

The two jumps carry the masses $\int\sqrt p\,\zeta\dd=\pm\frac12\sqrt p\log R=\pm a$, up to a negligible error. For two points in the same layer $v=1+O(p^{-1/2})$. If $t_1$, $t_2$ are in the two different layers, then $v=v_*+O(p^{-1/2})$, and the choice of $\Phi$ gives
\[
p\int We^{i\Psi}=-a^2e^{i(P-2\Phi)}+O(p^{-1/2})=a^2e^{i\theta}+O(p^{-1/2}).
\]
By Lemma \ref{variance}, $\sigma^2=a^2\beta_*+O(p^{-1/2})$. We put $E=\delta-a^2\beta_*$ and use Lemma \ref{expansion} as in the proof of Lemma \ref{limit}. The result is that
\[
p\begin{pmatrix}C-\cos X\\-C'/\pi-\sin X\\C''/\pi^2+C\end{pmatrix}
=\begin{pmatrix}a^2(c+\cos\theta)-sd\\ a^2(s+v_*\sin\theta)+cd-Es\\ 2Ec+a^2\beta_*\cos\theta\end{pmatrix}+O(p^{-1/2})
\]
uniformly for bounded parameters. Denote the limiting vector by $(F_1,F_2,F_3)$. With $A$ and $D$ as in the proof of Lemma \ref{saddle}, taken at $v=v_*$ as functions of $\theta$, we have
\[
cF_1+sF_2=a^2A(\theta)-\delta s^2,\qquad F_3=2c\delta-a^2D(\theta).
\]
By \eqref{opt} both vanish for $\theta=\theta_*$ and $a^2=\delta/J$. (If $c=0$ then $\cos\theta_*=0$ and $D(\theta_*)=0$.) The remaining combination $sF_1-cF_2$ contains $d$ with coefficient $-1$ and determines $d_*$. The zero is nondegenerate: since $A+\kappa_*D$ is stationary at $\theta_*$, the Jacobian determinant of $(a^2A,a^2D)$ with respect to $(a^2,\theta)$ is
\[
a^2(AD'-DA')=a^2D'(A+\kappa_*D)=a^2\,\beta_*\sin\theta_*\cdot JL\ne0 .
\]
Brouwer's theorem gives an exact solution at distance $O(p^{-1/2})$ from $(d_*,a_*,\theta_*)$, and the branch of $\nu$ is identified as in Section \ref{sec:upper}. With \eqref{T2} and $a_*=\sqrt{\delta/J}$ this completes the proof of Theorem \ref{signed}.

\begin{remark}
In the limiting system only $a^2$ occurs, so there is a second family with $a<0$, in which the interval between the close jumps carries the lower level. For finite $p$ its variation can be slightly smaller than the limiting constant; in our computations for $c=0$ this happens by an amount of order $p^{-1/2}$. This is consistent with \eqref{lowersigned}, whose error term has this size.
\end{remark}

\subsection{Extremal sequences}
\begin{proof}[Proof of Theorem \ref{signedrigid}]
Pass to a subsequence along which $e^{iX}$ converges and $m$, $n$ and $|n|$ converge weakly; the limits of $m$ and $n$ are again denoted by $m$, $n$. By \eqref{Ttau}, $\tau\to\tau_*=2\sqrt{\delta/J}$, and in the limit $\int\max(|dm|,|dn|)\le\tau_*$. Let $\kappa_*$ be the multiplier for the limiting value of $c$, with the sign of $\cos X$. By \eqref{Qid} the limit satisfies $\mathcal Q_{\kappa_*}(m,n)=\delta L=\frac14\tau_*^2G(\kappa_*)$. So it is a maximizer in Lemma \ref{atoms}, and by Lemma \ref{saddle} it has two atoms with $|v_0|=v_*$, that is, at distance $\frac\pi2(1-v_*)$ on the circle. The weak limit of $|n|$ dominates the limit measure $|n|$ and has the same total mass $\tau_*$, so they coincide. This proves the first claim, since $|V'|\dd/T(V)$ and $|n|/\tau$ have density ratio $1+O(p^{-1/2})$.

For the second claim multiply \eqref{x3} by $p$. The left side is $-\sin(\pi\nu)\,p\nu'''/\pi^2$ as in Section \ref{sec:rigid}. On the right side, $p(1-b^2)\to2(\delta-a_*^2\beta_*)$ with $a_*^2=\delta/J$ by Lemmas \ref{basic} and \ref{variance}. The weight $v_0(1-v_0^2)$ vanishes at $\Delta=0$ and $\Delta=\pi$, so the integral converges and only the pair of different atoms contributes, by $a_*^2v_*\beta_*\sin\theta_*$ with the signs of the construction. Hence $p\nu'''/\pi^2\to2(\delta-a_*^2\beta_*)+a_*^2v_*\beta_*\sin\theta_*/s$, which is the assertion. The limits do not depend on the subsequence.
\end{proof}

\section{Numerical illustration}
The proofs do not use this section. For $p=N+\alpha$ held exactly fixed we solved the three matching equations numerically. For $V\ge0$ we used potentials of the form \eqref{V}, with two changes: the layers have width $p^{-3}$, and for $c_*<0$ the pair of pulses sits at $\frac\pi2\pm\frac\pi p$, where it has the same phase as at $\frac\pi2\pm x_+$. For $c_*=0$ we took $K=1$. The computations are in double precision and are not certified. Derivatives in $\rho$ were computed by Cauchy sums on a circle, and the solutions were re-evaluated on a second grid, where all scaled residuals $\|\mathcal F_p\|_\infty$ were below $10^{-8}$. Whenever $c_*\ne0$, even and odd $N$ give opposite signs of $c_*$ and so test both positions of the pulses. The programs are included as ancillary files and print further cases. In one of them, $\delta=\frac12$, $\alpha=-\frac13$, $N=4096$, the solver finds the second family of Remark \ref{two}.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrrr}
\toprule
$\delta$ & $\alpha$ & $N$ & $T/p^{3/2}$ & limit & $\sqrt N\cdot$(difference) & $p\,\nu'''(p)$ & limit\\
\midrule
$1/2$ & $0$ & $4096$ & $4.21991$ & $4.00000$ & $14.074$ & $9.86651$ & $9.86960$\\
$1/2$ & $0$ & $4097$ & $4.22176$ & $4.00000$ & $14.194$ & $9.86651$ & $9.86960$\\
$1/2$ & $-1/4$ & $256$ & $7.33317$ & $6.82843$ & $8.076$ & $9.73293$ & $9.86960$\\
$1/2$ & $-1/4$ & $1024$ & $7.06333$ & $6.82843$ & $7.517$ & $9.83685$ & $9.86960$\\
$1/2$ & $-1/4$ & $4096$ & $6.94177$ & $6.82843$ & $7.254$ & $9.86158$ & $9.86960$\\
$1/2$ & $-1/4$ & $4097$ & $6.94220$ & $6.82843$ & $7.282$ & $9.86274$ & $9.86960$\\
$1/2$ & $1/4$ & $4096$ & $6.94002$ & $6.82843$ & $7.142$ & $9.87446$ & $9.86960$\\
$1/2$ & $1/4$ & $4097$ & $6.93958$ & $6.82843$ & $7.115$ & $9.87321$ & $9.86960$\\
$1/4$ & $0$ & $4096$ & $4.88454$ & $4.82843$ & $3.591$ & $4.93127$ & $4.93480$\\
$1/4$ & $0$ & $4097$ & $4.88484$ & $4.82843$ & $3.611$ & $4.93185$ & $4.93480$\\
$1$ & $1/3$ & $4096$ & $8.69892$ & $8.48528$ & $13.673$ & $19.72535$ & $19.73921$\\
$1$ & $1/3$ & $4097$ & $8.69859$ & $8.48528$ & $13.654$ & $19.72420$ & $19.73921$\\
$2$ & $3/10$ & $4096$ & $13.15092$ & $12.70228$ & $28.713$ & $39.43050$ & $39.47842$\\
$2$ & $3/10$ & $4097$ & $13.15157$ & $12.70228$ & $28.758$ & $39.43360$ & $39.47842$\\
\bottomrule
\end{tabular}
\smallskip
\caption{Matching pairs with $p=N+\alpha$. The scaled difference stays bounded in $N$, in agreement with Theorem \ref{main}, and $p\,\nu'''(p)$ approaches $2\pi^2\delta$.}
\end{table}

For potentials of arbitrary sign we solved the same equations with the two-level potentials \eqref{V2}, again with layers of width $p^{-3}$. Table \ref{tab2} compares the results with Theorems \ref{signed} and \ref{signedrigid}. The scaled residuals were below $2\cdot10^{-7}$; at $N\approx16384$ they are limited by double precision.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrrrrr}
\toprule
$\delta$ & $\alpha$ & $N$ & $c$ & $T/p^{3/2}$ & limit & $p\,\nu'''(p)$ & limit & $\Delta$ & $\Delta_*$\\
\midrule
$1/2$ & $0$ & $1024$ & $0.000$ & $3.82277$ & $3.77124$ & $7.47330$ & $7.40220$ & $0.7663$ & $0.7854$\\
$1/2$ & $0$ & $16385$ & $0.000$ & $3.78312$ & $3.77124$ & $7.41984$ & $7.40220$ & $0.7811$ & $0.7854$\\
$1/2$ & $-1/4$ & $1025$ & $0.707$ & $4.39122$ & $4.37716$ & $4.05379$ & $4.02881$ & $1.4722$ & $1.5007$\\
$1/2$ & $-1/4$ & $16384$ & $0.707$ & $4.37890$ & $4.37716$ & $4.04031$ & $4.02881$ & $1.4939$ & $1.5007$\\
$1/4$ & $1/10$ & $1024$ & $0.454$ & $2.94088$ & $2.93052$ & $2.46944$ & $2.45022$ & $1.3388$ & $1.3568$\\
$1/4$ & $1/10$ & $16384$ & $0.454$ & $2.93242$ & $2.93052$ & $2.45651$ & $2.45022$ & $1.3524$ & $1.3568$\\
$1$ & $1/3$ & $1025$ & $0.500$ & $5.96901$ & $5.92284$ & $9.59278$ & $9.43835$ & $1.3517$ & $1.3899$\\
$1$ & $1/3$ & $16384$ & $0.500$ & $5.92999$ & $5.92284$ & $9.48732$ & $9.43835$ & $1.3808$ & $1.3899$\\
$2$ & $3/10$ & $1024$ & $0.588$ & $8.63593$ & $8.53976$ & $17.94844$ & $17.61620$ & $1.3905$ & $1.4438$\\
$2$ & $3/10$ & $16385$ & $0.588$ & $8.55189$ & $8.53976$ & $17.73671$ & $17.61620$ & $1.4306$ & $1.4438$\\
$1/2$ & $9/20$ & $1025$ & $0.988$ & $4.61697$ & $4.60930$ & $3.43538$ & $3.31701$ & $1.5425$ & $1.5703$\\
$1/2$ & $9/20$ & $16385$ & $0.988$ & $4.60979$ & $4.60930$ & $3.32619$ & $3.31701$ & $1.5632$ & $1.5703$\\
\bottomrule
\end{tabular}
\smallskip
\caption{\label{tab2}Matching pairs without sign condition; $\Delta$ is the distance of the two jumps.}
\end{table}

\section*{Declarations}
This paper is part of AVEN, a research project initiated and directed by the author. The mathematics, the text and the programs were produced primarily by large language models. OpenAI ChatGPT produced the first version of the argument for $\delta=\frac12$, with the constant $4$ for free fractional part of $p$, and the improved lower bound for fixed fractional part. Anthropic Claude rederived these, found the matching construction for every fractional part and the two-point rigidity, extended the results to all $\delta>0$, solved the problem for potentials of arbitrary sign, and wrote this text. A separate instance of Anthropic Claude was used as an adversarial checker in several rounds; this is not peer review. No human has checked the proofs, and there is no formal verification. A reader who wants to test the paper should begin with Lemmas \ref{limit}, \ref{positive} and \ref{saddle}. The author received no funding for this work and has no competing interests.

\end{document}